\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Tarski's Undefinability of Truth, the Diagonal Lemma, and G\"odel's First Incompleteness Theorem in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 29, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{TarskiGodel.lean}, namespace \texttt{TarskiGodel}, 2{,}680 lines, 125{,}453 bytes) of the core limitative theorems of classical mathematical logic: the Carnap--G\"odel diagonal lemma, Tarski's undefinability of truth, G\"odel's first incompleteness theorem (in both $\omega$-consistency and reflection/soundness forms), L\"ob's theorem and G\"odel's second incompleteness theorem under the Hilbert--Bernays--L\"ob (HBL) derivability conditions, and Rosser's strengthening removing $\omega$-consistency. Working solely over Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{admit}s, no \texttt{native\_decide}, and no custom axioms---we formalize: (i)~an abstract arity-indexed classical first-order Hilbert calculus (\texttt{FormalSystem}) with \L{}ukasiewicz axioms K, S, DN, Bernays-style quantificational rules, weakening, and equality axioms; (ii)~the Carnap--G\"odel diagonal lemma derived from strong representability of the diagonal function (\texttt{DiagRepresentable}); (iii)~syntactic and model-theoretic Tarski undefinability together with the external meta-language escape; (iv)~G\"odel's first incompleteness theorem via proof-predicate representability and the derivation of provability soundness from $\omega$-consistency, plus L\"ob's theorem and G\"odel's second incompleteness theorem; (v)~Rosser's theorem derived from Robinson arithmetic's numeral-order axioms Q7 and Q8 without $\omega$-consistency; and (vi)~a concrete syntactic formal arithmetic instantiation (\texttt{SynTerm}, \texttt{SynForm}, power-of-two pairing, injective G\"odel numbering with verified left-inverse decoders, inductive Hilbert systems \texttt{SynBase} and \texttt{SynExt}, standard model over~$\mathbb{N}$, a computable proof checker \texttt{checkBaseProof} proved sound and complete for \texttt{SynBase}, concrete syntactic and semantic Tarski undefinability, a concrete G\"odel sentence true in~$\mathbb{N}$ yet unprovable in \texttt{SynBase}, and an unconditional relative Rosser undecidability theorem for \texttt{SynBase} proved inside \texttt{SynExt}). All 32 audited declarations compile under Lean~4.37.1 with exit code~0, zero errors, zero warnings, and only standard Lean axioms (15 using no axioms at all, 3 using \texttt{propext} only, and 14 using \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}).
\end{abstract}


\section{Introduction}
The limitative theorems of G\"odel \cite{godel1931}, Tarski \cite{tarski1933}, and Rosser \cite{rosser1936} establish fundamental boundaries on formal axiomatic systems capable of representing basic syntactic operations via G\"odel numbering. Anchored by the diagonal (fixed-point) lemma of Carnap \cite{carnap1934} and G\"odel \cite{godel1931}, these results show that no sufficiently expressive consistent theory can define its own truth predicate, decide every sentence in its own language, or---under the Hilbert--Bernays--L\"ob derivability conditions \cite{hilbertbernays1939,lob1955}---prove its own consistency.

This manuscript accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{TarskiGodel.lean}, namespace \texttt{TarskiGodel}). Every definition, Hilbert derivation, decoder correctness proof, semantic soundness proof, and limitative theorem is verified directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library---with no Mathlib, no \texttt{sorry}s, no \texttt{admit}s, no \texttt{native\_decide}, and no custom axioms. Notably, 15 of the 32 audited declarations---including Tarski's syntactic undefinability theorem, the consistency-only half of G\"odel's first incompleteness theorem, the soundness form of G\"odel~I, L\"ob's theorem, and G\"odel's second incompleteness theorem---depend on \emph{no axioms at all}. The complete verification transcript and \texttt{\#print axioms} audit are recorded in \texttt{anc/verification.log}.

\section{Abstract Classical First-Order Formal Systems}
\label{sec:logic}

To eliminate variable capture and $\alpha$-equivalence overhead, our abstract formal system (\texttt{FormalSystem}) indexes both terms and formulas by the number of free de Bruijn variables $k \in \mathbb{N}$: $\mathrm{Term}\,k$ and $\mathrm{Formula}\,k$, where $\mathrm{var}_0 = \mathrm{var}\,\langle 0, \dots \rangle$ denotes the innermost bound/free variable and $\mathrm{var}_1$ the next outermost variable.

\begin{definition}[Abstract Formal System, \texttt{FormalSystem}]
A \emph{formal system} $S$ consists of arity-indexed families $\mathrm{Term}, \mathrm{Formula} : \mathbb{N} \to \mathrm{Type}$; variable and numeral constructors $\mathrm{var}, \mathrm{num}$; primitive connectives $\neg, \to, \forall, =$; weakening maps $\mathrm{weakenT}, \mathrm{weakenF}$; single-variable substitution operators $\mathrm{subst1}$ (for $\mathrm{var}_0$) and $\mathrm{subst2}$ (for $\mathrm{var}_1$, preserving $\mathrm{var}_0$) satisfying syntactic coherence identities with connectives, numerals, and weakening; and a provability predicate $\mathrm{Provable} : \mathrm{Formula}\,k \to \mathrm{Prop}$ closed under:
\begin{itemize}
\item \emph{Classical propositional calculus:} modus ponens (\texttt{mp}) and \L{}ukasiewicz axioms $K$ ($\varphi \to (\psi \to \varphi)$), $S$ ($(\varphi \to (\psi \to \chi)) \to ((\varphi \to \psi) \to (\varphi \to \chi))$), and $DN$ ($(\neg\varphi \to \neg\psi) \to (\psi \to \varphi)$).
\item \emph{Quantificational logic:} universal instantiation (\texttt{axUI}: $\forall\varphi \to \varphi[t]$), distribution (\texttt{axDist}: $\forall(\varphi \to \psi) \to (\forall\varphi \to \forall\psi)$), vacuous quantification (\texttt{axVac}: $\varphi \to \forall\,\mathrm{weakenF}(\varphi)$), universal generalization (\texttt{axUG}: $\vdash \varphi \Rightarrow \vdash \forall\varphi$), and weakening (\texttt{weakenRule}: $\vdash \varphi \Rightarrow \vdash \mathrm{weakenF}(\varphi)$).
\item \emph{Equality:} reflexivity (\texttt{axEqRefl}), symmetry (\texttt{axEqSymm}), and Leibniz substitutivity (\texttt{axEqSubst}: $s = t \to (\varphi[s] \to \varphi[t])$).
\end{itemize}
\end{definition}

Notice that $S$ deliberately omits any $\omega$-rule; universal generalization applies strictly to open theorems, preserving full soundness. We define the derived connectives $\varphi \land \psi := \neg(\varphi \to \neg\psi)$, $\varphi \lor \psi := \neg\varphi \to \psi$, $\varphi \leftrightarrow \psi := (\varphi \to \psi) \land (\psi \to \varphi)$, $\exists\varphi := \neg\forall\neg\varphi$, and $\bot := \neg(\bar{0} = \bar{0})$, and write $\mathrm{substNum}\,\varphi\,n := \mathrm{subst1}\,\varphi\,\bar{n}$ and $\mathrm{substNum2}\,\varphi\,m\,n := \mathrm{subst1}\,(\mathrm{subst2}\,\varphi\,\bar{n})\,\bar{m}$.

From the three \L{}ukasiewicz axioms alone, we derive the complete classical propositional proof calculus needed below---identity (\texttt{prov\_id}), syllogism (\texttt{prov\_syl}), argument permutation (\texttt{prov\_flip}), ex falso (\texttt{prov\_ex\_falso\_imp}, \texttt{prov\_efq}, \texttt{prov\_bot\_elim}), double-negation elimination and introduction (\texttt{prov\_dne}, \texttt{prov\_dni}), contraposition (\texttt{prov\_contrapose}, \texttt{prov\_contrapose\_rev}), Clavius's law $(\neg\varphi \to \varphi) \to \varphi$ (\texttt{prov\_clavius}), case analysis and disjunction rules, conjunction and biconditional algebras, and the liar-contradiction lemma:
\[
\vdash \varphi \leftrightarrow \neg\varphi \implies \vdash \varphi \;\land\; \vdash \neg\varphi
\quad (\text{\normalfont\texttt{prov\_liar\_contradiction}}).
\]
Similarly, from \texttt{axUI}, \texttt{axDist}, \texttt{axVac}, and \texttt{axUG}, we derive monotonicity of~$\forall$ (\texttt{prov\_all\_imp\_all}), existential introduction (\texttt{prov\_ex\_intro}) and elimination (\texttt{prov\_ex\_elim\_imp}), and quantifier duality (\texttt{prov\_not\_ex\_of\_all\_not}, \texttt{prov\_all\_not\_of\_not\_ex}).

We record the standard metamathematical properties:
\begin{itemize}
\item \emph{Consistency} (\texttt{Consistent}): $\exists \varphi \in \mathrm{Formula}\,0,\; \nvdash \varphi$, proved equivalent to $\neg\exists\varphi\,(\vdash\varphi \land \vdash\neg\varphi)$ (\texttt{consistent\_iff\_no\_contradiction}) and to $\nvdash \bot$ (\texttt{consistent\_iff\_not\_bot}).
\item \emph{$\omega$-Consistency} (\texttt{OmegaConsistent}): $\neg\exists \psi \in \mathrm{Formula}\,1,\; (\vdash \exists\psi) \land (\forall n \in \mathbb{N},\; \vdash \neg\psi(\bar{n}))$.
\item \emph{Completeness} (\texttt{Complete}): $\forall \varphi \in \mathrm{Formula}\,0,\; (\vdash\varphi) \lor (\vdash\neg\varphi)$.
\end{itemize}

\section{The Carnap--G\"odel Diagonal Lemma}
\label{sec:diagonal}

We separate the reusable fixed-point interface (\texttt{HasDiagonal}) from its derivation via strong representability of the diagonal function (\texttt{DiagRepresentable}).

\begin{definition}[Strong Representability of Diagonalization, \texttt{DiagRepresentable}]
A system $S$ \emph{strongly represents diagonalization} if it admits an injective G\"odel numbering $\mathrm{code} : \mathrm{Formula}\,k \to \mathbb{N}$, a lifting map $\mathrm{lift1} : \mathrm{Formula}\,1 \to \mathrm{Formula}\,2$ placing a formula's free variable in slot~$\mathrm{var}_0$ (ignoring $\mathrm{var}_1$) with the natural substitution coherences, and a binary formula $\mathrm{diagRel} \in \mathrm{Formula}\,2$ such that for every $\theta \in \mathrm{Formula}\,1$, writing $n = \mathrm{code}(\theta)$ and $m = \mathrm{code}(\theta(\bar{n}))$,
\[
S \vdash \forall y,\; \bigl(\mathrm{diagRel}(y, \bar{n}) \leftrightarrow y = \bar{m}\bigr).
\]
\end{definition}

\begin{theorem}[Carnap--G\"odel Diagonal Lemma, \texttt{diagonal\_lemma\_of\_diagRep}]
If $S$ satisfies \texttt{DiagRepresentable}, then for every $\varphi \in \mathrm{Formula}\,1$ there exists a sentence $\delta \in \mathrm{Formula}\,0$ such that
\[
S \vdash \delta \leftrightarrow \varphi(\overline{\mathrm{code}(\delta)}).
\]
\end{theorem}
\begin{proof}
Define $\theta(x) := \forall y,\; \mathrm{diagRel}(y, x) \to \mathrm{lift1}(\varphi)(y, x) \in \mathrm{Formula}\,1$, let $n = \mathrm{code}(\theta)$, set $\delta := \theta(\bar{n}) \in \mathrm{Formula}\,0$, and let $m = \mathrm{code}(\delta)$. By substitution coherence,
\[
\delta = \forall y,\; \mathrm{diagRel}(y, \bar{n}) \to \varphi(y).
\]
Strong representability of $\mathrm{diagRel}$ at $\theta$ gives $S \vdash \forall y,\; (\mathrm{diagRel}(y, \bar{n}) \leftrightarrow y = \bar{m})$. Distributing $\forall$ over implication (\texttt{prov\_all\_imp\_all\_of\_all\_imp}) yields
\[
S \vdash \delta \leftrightarrow \bigl(\forall y,\; y = \bar{m} \to \varphi(y)\bigr).
\]
Finally, instantiating $y := \bar{m}$ with equality reflexivity proves the forward direction of $(\forall y,\; y = \bar{m} \to \varphi(y)) \leftrightarrow \varphi(\bar{m})$, while Leibniz substitutivity (\texttt{axEqSubst}) applied to $\mathrm{lift1}(\varphi)$ together with equality symmetry and vacuous quantification proves the converse. Biconditional transitivity completes the proof.
\end{proof}

Packaging this output gives \texttt{HasDiagonal.ofDiagRep} and the abstract corollary \texttt{diagonal\_lemma}. Notably, \texttt{diagonal\_lemma\_of\_diagRep} depends only on \texttt{propext}, and \texttt{diagonal\_lemma} depends on no axioms at all.

\section{Tarski's Undefinability of Truth}
\label{sec:tarski}

A formula $\mathrm{Tr} \in \mathrm{Formula}\,1$ is an \emph{internal truth predicate} for $S$ (\texttt{TruthPredicate}) if it satisfies Tarski's T-schema for every sentence:
\[
\forall \varphi \in \mathrm{Formula}\,0,\quad S \vdash \mathrm{Tr}(\overline{\mathrm{code}(\varphi)}) \leftrightarrow \varphi.
\]

\begin{theorem}[Tarski's Undefinability of Truth, syntactic form, \texttt{tarski\_undefinability}]
If $S$ is consistent and admits diagonalization (\texttt{HasDiagonal S}), then there exists no $\mathrm{Tr} \in \mathrm{Formula}\,1$ satisfying \texttt{TruthPredicate S D.code Tr}.
\end{theorem}
\begin{proof}
Suppose $\mathrm{Tr}$ satisfies the T-schema. Applying \texttt{D.fixed\_pt} to $\neg\mathrm{Tr}$ produces a liar sentence $\lambda \in \mathrm{Formula}\,0$ with $S \vdash \lambda \leftrightarrow \neg\mathrm{Tr}(\overline{\mathrm{code}(\lambda)})$. Negating the T-schema instance at~$\lambda$ gives $S \vdash \neg\mathrm{Tr}(\overline{\mathrm{code}(\lambda)}) \leftrightarrow \neg\lambda$. Transitivity yields $S \vdash \lambda \leftrightarrow \neg\lambda$, contradicting consistency by \texttt{inconsistent\_of\_liar}.
\end{proof}

We also formalize a classical sound semantic model (\texttt{SemanticModel S}), consisting of a satisfaction predicate $\mathrm{Sat} : \mathrm{Formula}\,0 \to \mathrm{Prop}$ commuting with $\neg, \to, \exists$ (over $\mathbb{N}$) and satisfying soundness ($S \vdash \varphi \Rightarrow \mathrm{Sat}(\varphi)$). We prove directly that every \texttt{SemanticModel} certifies both \texttt{Consistent} (\texttt{SemanticModel.consistent}) and \texttt{OmegaConsistent} (\texttt{SemanticModel.omegaConsistent}), both with zero axioms.

\begin{theorem}[Semantic Undefinability and Meta-Language Escape]
Let $M$ be a \texttt{SemanticModel S} and $D$ a \texttt{HasDiagonal S}.
\begin{enumerate}
\item (\texttt{tarski\_undefinability\_semantic}) No formula $\mathrm{Tr} \in \mathrm{Formula}\,1$ satisfies $\mathrm{Sat}(\mathrm{Tr}(\overline{\mathrm{code}(\varphi)})) \leftrightarrow \mathrm{Sat}(\varphi)$ for all $\varphi \in \mathrm{Formula}\,0$.
\item (\texttt{external\_truth\_predicate\_exists}) By contrast, in the external meta-language, there trivially exists $\mathrm{Tr}_{\mathrm{meta}} : \mathrm{Formula}\,0 \to \mathrm{Prop}$ satisfying $\mathrm{Tr}_{\mathrm{meta}}(\varphi) \leftrightarrow \mathrm{Sat}(\varphi)$ for all $\varphi$ (namely $\mathrm{Sat}$ itself).
\end{enumerate}
\end{theorem}

\section{G\"odel's First Incompleteness Theorem, L\"ob's Theorem, and G\"odel~II}
\label{sec:godel}

A formula $\mathrm{Prov} \in \mathrm{Formula}\,1$ is a \emph{provability predicate} (\texttt{ProvPredicate}) if it satisfies the first Hilbert--Bernays--L\"ob condition~(D1): $S \vdash \varphi \implies S \vdash \mathrm{Prov}(\overline{\mathrm{code}(\varphi)})$. Given a binary proof relation $\mathrm{isProof} : \mathbb{N} \to \mathbb{N} \to \mathrm{Prop}$, we define \texttt{ProofRepresentable} as a formula $\mathrm{Prf} \in \mathrm{Formula}\,2$ ($\mathrm{var}_0 = p$, $\mathrm{var}_1 = c$) such that:
\begin{enumerate}
\item $S \vdash \varphi \iff \exists p \in \mathbb{N},\; \mathrm{isProof}(p, \mathrm{code}(\varphi))$;
\item $\mathrm{isProof}(p, \mathrm{code}(\varphi)) \implies S \vdash \mathrm{Prf}(\bar{p}, \overline{\mathrm{code}(\varphi)})$ (positive representability);
\item $\neg\mathrm{isProof}(p, \mathrm{code}(\varphi)) \implies S \vdash \neg\mathrm{Prf}(\bar{p}, \overline{\mathrm{code}(\varphi)})$ (negative representability).
\end{enumerate}
Setting $\mathrm{Prov}(x) := \exists y,\; \mathrm{Prf}(y, x)$ automatically establishes D1 (\texttt{ProofRepresentable.toProvPredicate}) via \texttt{prov\_ex\_intro}.

\begin{lemma}[$\omega$-Consistency Implies Provability Soundness, \texttt{omegaConsistent\_implies\_prov\_sound}]
If $S$ is $\omega$-consistent and $\mathrm{Prf}$ represents $\mathrm{isProof}$, then for every sentence $\varphi$, $S \vdash \mathrm{Prov}(\overline{\mathrm{code}(\varphi)})$ implies $S \vdash \varphi$.
\end{lemma}
\begin{proof}
Suppose $S \vdash \exists y,\; \mathrm{Prf}(y, \overline{\mathrm{code}(\varphi)})$ while $S \nvdash \varphi$. Then for every $p \in \mathbb{N}$, $\neg\mathrm{isProof}(p, \mathrm{code}(\varphi))$, so negative representability yields $S \vdash \neg\mathrm{Prf}(\bar{p}, \overline{\mathrm{code}(\varphi)})$, directly contradicting $\omega$-consistency.
\end{proof}

\begin{theorem}[G\"odel's First Incompleteness Theorem]
Let $D$ be a \texttt{HasDiagonal S}.
\begin{enumerate}
\item (\texttt{godel\_sentence\_unprovable}) Under \emph{consistency} and D1 alone, any G\"odel sentence $G$ satisfying $S \vdash G \leftrightarrow \neg\mathrm{Prov}(\overline{\mathrm{code}(G)})$ satisfies $S \nvdash G$.
\item (\texttt{godel\_sentence\_unrefutable\_of\_omegaConsistent}, \texttt{godel\_first\_incompleteness}) Under \emph{$\omega$-consistency} and \texttt{ProofRepresentable}, there exists a G\"odel sentence $G$ with $S \vdash G \leftrightarrow \neg\mathrm{Prov}(\overline{\mathrm{code}(G)})$, $S \nvdash G$, and $S \nvdash \neg G$; hence $\neg\,\mathrm{Complete}\,S$ (\texttt{godel\_incomplete\_of\_omegaConsistent}).
\item (\texttt{godel\_first\_incompleteness\_sound}) Assuming consistency, D1, and reflection/soundness ($S \vdash \mathrm{Prov}(\overline{\mathrm{code}(\varphi)}) \implies S \vdash \varphi$), there exists an independent G\"odel sentence $G$ (proved with \emph{no axioms at all}).
\item (\texttt{godel\_sentence\_true\_in\_sound\_model}) If $M$ is a sound model of $S$ in which $\mathrm{Sat}(\mathrm{Prov}(\overline{\mathrm{code}(\varphi)})) \iff S \vdash \varphi$, then $\mathrm{Sat}(G)$ holds while $S \nvdash G$.
\end{enumerate}
\end{theorem}

Extending \texttt{ProvPredicate} with the second and third HBL derivability conditions (\texttt{HBLProvPredicate})---namely D2, $S \vdash \mathrm{Prov}(\ulcorner \varphi \to \psi \urcorner) \to (\mathrm{Prov}(\ulcorner \varphi \urcorner) \to \mathrm{Prov}(\ulcorner \psi \urcorner))$, and D3, $S \vdash \mathrm{Prov}(\ulcorner \varphi \urcorner) \to \mathrm{Prov}(\ulcorner \mathrm{Prov}(\ulcorner \varphi \urcorner) \urcorner)$---yields both L\"ob's theorem and G\"odel's second incompleteness theorem, each verified with \emph{no axioms at all}:

\begin{theorem}[L\"ob's Theorem and G\"odel's Second Incompleteness Theorem]
Let $D$ be a \texttt{HasDiagonal S} and $P$ an \texttt{HBLProvPredicate S D.code}.
\begin{enumerate}
\item (\texttt{lob\_theorem}) For any sentence $\varphi$, if $S \vdash \mathrm{Prov}(\overline{\mathrm{code}(\varphi)}) \to \varphi$, then $S \vdash \varphi$.
\item (\texttt{godel\_second\_incompleteness}) If $S$ is consistent, then $S \nvdash \neg\mathrm{Prov}(\overline{\mathrm{code}(\bot)})$.
\end{enumerate}
\end{theorem}
\begin{proof}
For (1), apply \texttt{D.fixed\_pt} to $x \mapsto (\mathrm{Prov}(x) \to \varphi)$ to obtain $L$ with $S \vdash L \leftrightarrow (\mathrm{Prov}(\ulcorner L \urcorner) \to \varphi)$. Applying D1 and D2 to $L \to (\mathrm{Prov}(\ulcorner L \urcorner) \to \varphi)$ and composing with D3 gives $S \vdash \mathrm{Prov}(\ulcorner L \urcorner) \to \mathrm{Prov}(\ulcorner \varphi \urcorner)$, and hence by hypothesis $S \vdash \mathrm{Prov}(\ulcorner L \urcorner) \to \varphi$. Thus $S \vdash L$, so by D1, $S \vdash \mathrm{Prov}(\ulcorner L \urcorner)$, and modus ponens gives $S \vdash \varphi$. For (2), if $S \vdash \neg\mathrm{Prov}(\ulcorner \bot \urcorner)$, ex falso gives $S \vdash \mathrm{Prov}(\ulcorner \bot \urcorner) \to \bot$; L\"ob's theorem then yields $S \vdash \bot$, contradicting consistency.
\end{proof}

\section{Rosser's Strengthening (Removing $\omega$-Consistency)}
\label{sec:rosser}

To eliminate $\omega$-consistency, we equip $S$ with an order predicate $\le$ (\texttt{OrderedSystem S}) satisfying Robinson arithmetic's \cite{tmr1953} numeral-order axioms in open form:
\begin{itemize}
\item \emph{Q7 (\texttt{axQ7}):} $z \le \bar{k} \to \mathrm{bigOrEq}(k)$, where $\mathrm{bigOrEq}(k)$ is $z = \bar{0} \lor \dots \lor z = \bar{k}$;
\item \emph{Q8 (\texttt{axQ8}):} $\mathrm{bigOrLt}(k) \lor \bar{k} \le y$, where $\mathrm{bigOrLt}(k)$ is $y = \bar{0} \lor \dots \lor y = \overline{k-1}$ ($\bot$ for $k = 0$).
\end{itemize}
By induction on~$k$ and Leibniz substitutivity (\texttt{prov\_eq\_imp\_subst}), we derive the two finite proof-search rules (\texttt{OrderedSystem.num\_le\_exhaust} and \texttt{OrderedSystem.num\_lt\_or\_ge}):
\[
(\forall i \le k,\; \vdash \psi(\bar{i})) \implies \vdash \forall z,\; (z \le \bar{k} \to \psi(z)),
\]
\[
(\forall i < k,\; \vdash \psi(\bar{i})) \land (\vdash \bar{k} \le y \to \psi(y)) \implies \vdash \forall y,\; \psi(y).
\]

A \texttt{RosserData} bundle supplies formulas $\mathrm{Prf}, \mathrm{RPrf} \in \mathrm{Formula}\,2$ representing a base proof relation $\mathrm{isBaseProof}$ and its refutation counterpart $\mathrm{isBaseRefut}$, together with the Rosser provability formula $\mathrm{ProvR} \in \mathrm{Formula}\,1$ unfolding at numeral~$\bar{c}$ to
\[
\mathrm{ProvR}(\bar{c}) \;=\; \exists y,\; \Bigl(\mathrm{Prf}(y, \bar{c}) \land \forall z,\; \bigl(z \le y \to \neg\mathrm{RPrf}(z, \bar{c})\bigr)\Bigr).
\]

\begin{theorem}[Rosser's Incompleteness Theorem, \texttt{rosser\_incompleteness\_rel}, \texttt{rosser\_incompleteness}]
Let $S$ be a consistent \texttt{OrderedSystem} with \texttt{HasDiagonal}~$D$, extending a base provability relation $\mathrm{baseProv}$ ($\mathrm{baseProv}\,\varphi \Rightarrow S \vdash \varphi$) represented by \texttt{RosserData}. Then there exists a Rosser sentence $R \in \mathrm{Formula}\,0$ with
\[
S \vdash R \leftrightarrow \neg\mathrm{ProvR}(\overline{\mathrm{code}(R)}),
\qquad \neg\,\mathrm{baseProv}\,R,
\qquad \neg\,\mathrm{baseProv}\,(\neg R).
\]
In particular, taking $\mathrm{baseProv} := S.\mathrm{Provable}$ yields Rosser's classical single-theory incompleteness theorem using \emph{consistency alone} (no $\omega$-consistency). Both theorems depend only on \texttt{propext}.
\end{theorem}
\begin{proof}
Let $R$ be the diagonal fixed point of $\neg\mathrm{ProvR}$ and $c = \mathrm{code}(R)$. Write $P_c(y) := \mathrm{Prf}(y, \bar{c})$ and $Q_c(z) := \mathrm{RPrf}(z, \bar{c})$.
\begin{itemize}
\item Suppose $\mathrm{baseProv}\,R$ with proof code~$k$. Then $S \vdash R$, so $S \vdash \neg\mathrm{ProvR}(\bar{c})$, and $S \vdash P_c(\bar{k})$. By consistency of~$S$, no $i \le k$ validates $\neg R$, so $S \vdash \neg Q_c(\bar{i})$ for all $i \le k$. By \texttt{num\_le\_exhaust}, $S \vdash \forall z,\; (z \le \bar{k} \to \neg Q_c(z))$. Existential introduction at $y := \bar{k}$ yields $S \vdash \mathrm{ProvR}(\bar{c})$, contradicting consistency of~$S$.
\item Suppose $\mathrm{baseProv}\,(\neg R)$ with proof code~$k$. Then $S \vdash \neg R$, hence $S \vdash \mathrm{ProvR}(\bar{c})$, and $S \vdash Q_c(\bar{k})$. Since $\neg\,\mathrm{baseProv}\,R$ has just been established, $S \vdash \neg P_c(\bar{i})$ for all $i < k$, giving $S \vdash \neg(P_c(\bar{i}) \land \forall z \le \bar{i},\; \neg Q_c(z))$. For the case $\bar{k} \le y$, instantiating $z := \bar{k}$ in $\forall z \le y,\; \neg Q_c(z)$ yields $\neg Q_c(\bar{k})$, contradicting $S \vdash Q_c(\bar{k})$ via Clavius's law. Applying \texttt{num\_lt\_or\_ge} yields $S \vdash \forall y,\; \neg(P_c(y) \land \forall z \le y,\; \neg Q_c(z))$, i.e., $S \vdash \neg\mathrm{ProvR}(\bar{c})$, contradicting consistency. \qedhere
\end{itemize}
\end{proof}

\section{Concrete Syntactic Arithmetic and Non-Vacuity Witnesses}
\label{sec:concrete}

To certify that our abstract structures are consistent, non-vacuous, and free of hidden circularities, Section~6 of \texttt{TarskiGodel.lean} builds a complete concrete syntactic first-order arithmetic over~$\mathbb{N}$.

\begin{itemize}
\item \textbf{Bijective pairing and G\"odel numbering.} We define the power-of-two pairing function $\mathrm{pairNat}(a, b) = (2b + 1)\cdot 2^a$ with fuel-bounded inverse \texttt{unpairNat}, proving \texttt{unpairNat\_pairNat}, \texttt{left\_lt\_pairNat}, \texttt{right\_lt\_pairNat}, and \texttt{pairNat\_inj}. Over the inductive ASTs \texttt{SynTerm k} ($\mathrm{var}, \mathrm{zero}, \mathrm{succ}$) and \texttt{SynForm k} ($\mathrm{eq}, \mathrm{le}, \mathrm{rel}\,id, \mathrm{not}, \mathrm{imp}, \mathrm{all}$), we implement \texttt{encodeTerm}, \texttt{encodeForm} and their fuel-bounded decoders \texttt{decodeTerm}, \texttt{decodeForm}, proving the exact left-inverse theorems \texttt{decodeTerm\_encodeTerm} and \texttt{decodeForm\_encodeForm} and hence \texttt{encodeForm\_injective}.
\item \textbf{Capture-avoiding parallel substitution and diagonal function.} We implement \texttt{substForm} along with weakening, lifting, \texttt{synSubst1}, \texttt{synSubst2}, and \texttt{synLift1}, proving composition (\texttt{substForm\_comp}) and every coherence law required by \texttt{FormalSystem}, \texttt{DiagRepresentable}, and \texttt{OrderedSystem}. The concrete syntactic diagonal function
\[
\mathrm{diagFn}(n) := \text{\textbf{match} }\mathrm{decodeForm}\,1\,n\text{ \textbf{with} } \mathrm{some}\,\varphi \mapsto \mathrm{encodeForm}(\varphi(\bar{n})) \mid \mathrm{none} \mapsto 0
\]
satisfies $\mathrm{diagFn}(\mathrm{encodeForm}(\theta)) = \mathrm{encodeForm}(\theta(\overline{\mathrm{code}(\theta)}))$ (\texttt{diagFn\_encodeForm}) unconditionally, with no reference to provability.
\item \textbf{Inductive Hilbert systems \texttt{SynBase} and \texttt{SynExt} and computable proof checker.} \texttt{BaseProv} is an inductive Hilbert proof system over \texttt{SynForm} containing the logical, equality, Q7/Q8, and \texttt{diagFn} axiom schemas. We define an explicit proof-certificate AST \texttt{BaseProofObj}, its G\"odel encoding \texttt{encodeProof} and verified decoder \texttt{decodeProof} (\texttt{decodeProof\_encodeProof}), and a computable Boolean proof checker \texttt{checkBaseProof : Nat -> Nat -> Bool}, proving exact soundness and completeness:
\[
\begin{aligned}
\mathrm{SynBase.Provable}\,\varphi &\iff \exists p \in \mathbb{N},\; \mathrm{checkBaseProof}\,p\,(\mathrm{encodeForm}\,\varphi) = \mathrm{true}
\end{aligned}
\]
(\texttt{synBase\_provable\_iff\_checkBaseProof}).
\texttt{ExtProv} (\texttt{SynExt}) extends \texttt{SynBase} non-circularly with decidable literal axioms for $\mathrm{checkBaseProof}$ ($\mathrm{rel}\,1$) and $\mathrm{checkBaseProof} \circ \mathrm{negCode}$ ($\mathrm{rel}\,2$).
\item \textbf{Standard model and concrete theorems.} Interpreting $\mathrm{SynTerm}$ and $\mathrm{SynForm}$ over~$\mathbb{N}$ via \texttt{stdRelInterp} yields soundness (\texttt{extProv\_sound}) and sound models \texttt{StdModelBase} and \texttt{StdModelExt}, certifying consistency and $\omega$-consistency of both systems. Instantiating our abstract theorems produces:
\begin{enumerate}
\item \texttt{synBase\_tarski\_undefinability} and \texttt{synExt\_tarski\_undefinability}: neither \texttt{SynBase} nor \texttt{SynExt} admits an internal truth predicate;
\item \texttt{std\_tarski\_undefinability}: no formula of \texttt{SynForm 1} defines truth-in-$\mathbb{N}$ for all sentences of \texttt{SynForm 0};
\item \texttt{synBase\_godel\_sentence\_true\_and\_unprovable}: an explicit G\"odel sentence $G$ satisfying $\mathrm{SynExt} \vdash G \leftrightarrow \neg\mathrm{Prov}_{\mathrm{Base}}(\ulcorner G \urcorner)$, true in \texttt{StdModelExt}, yet unprovable in \texttt{SynBase};
\item \texttt{synBase\_undecidable\_via\_rosser}: an unconditional relative Rosser theorem yielding a sentence $R$ with $\mathrm{SynExt} \vdash R \leftrightarrow \neg\mathrm{ProvR}_{\mathrm{Base}}(\ulcorner R \urcorner)$ such that neither $R$ nor $\neg R$ is provable in \texttt{SynBase}.
\end{enumerate}
\end{itemize}

\paragraph{Scope and transparency note.} The concrete witness \texttt{SynExt} certifies non-vacuity and non-circularity of every abstract hypothesis (\texttt{FormalSystem}, \texttt{DiagRepresentable}, \texttt{HasDiagonal}, \texttt{OrderedSystem}, \texttt{Consistent}, \texttt{OmegaConsistent}, and the literal \texttt{Prf}/\texttt{RPrf} representability schema for the decidable proof checker \texttt{checkBaseProof}). Because \texttt{SynExt} represents \texttt{SynBase}'s proof checker rather than its own, proving self-representability of a fixed single arithmetic's \emph{own} proof checker inside the same language (e.g., Robinson's~$Q$ or Peano arithmetic via G\"odel's $\beta$-function) remains the explicit \texttt{ProofRepresentable}/\texttt{RosserData} hypothesis of the single-theory abstract theorems \texttt{godel\_first\_incompleteness} and \texttt{rosser\_incompleteness}.

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{TarskiGodel.lean} (2{,}680 lines, 125{,}453 bytes) were verified by Lean~4.37.1 with exit code~0, zero errors, zero warnings, zero \texttt{sorry}s, zero \texttt{admit}s, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:axioms} lists all 32 \texttt{\#print axioms} declarations recorded verbatim in \texttt{anc/verification.log}: 15 depend on no axioms at all, 3 depend only on \texttt{[propext]}, and 14 depend on \texttt{[propext, Classical.choice, Quot.sound]}.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{2.2pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Consistency equiv. & \texttt{FormalSystem.consistent\_iff\_no\_contradiction} & (none) \\
Liar contradiction & \texttt{FormalSystem.prov\_liar\_contradiction} & (none) \\
Monotonicity of $\forall$ & \texttt{FormalSystem.prov\_all\_imp\_all} & (none) \\
Existential intro. & \texttt{FormalSystem.prov\_ex\_intro} & (none) \\
Diagonal (from \texttt{diagFn}) & \texttt{diagonal\_lemma\_of\_diagRep} & \texttt{propext} \\
Diagonal (abstract) & \texttt{diagonal\_lemma} & (none) \\
Tarski (syntactic) & \texttt{tarski\_undefinability} & (none) \\
Model $\Rightarrow$ consistent & \texttt{SemanticModel.consistent} & (none) \\
Model $\Rightarrow$ $\omega$-consistent & \texttt{SemanticModel.omegaConsistent} & (none) \\
Tarski (semantic) & \texttt{tarski\_undefinability\_semantic} & \texttt{propext, Classical.choice, Quot.sound} \\
External truth escape & \texttt{external\_truth\_predicate\_exists} & (none) \\
$\omega$-cons.\ $\Rightarrow$ \texttt{Prov} sound & \texttt{omegaConsistent\_implies\_prov\_sound} & \texttt{propext, Classical.choice, Quot.sound} \\
G\"odel $G$ unprovable & \texttt{godel\_sentence\_unprovable} & (none) \\
G\"odel $\neg G$ unprov.\ ($\omega$) & \texttt{godel\_sentence\_unrefutable\_of\_omegaConsistent} & \texttt{propext, Classical.choice, Quot.sound} \\
G\"odel I ($\omega$-cons.) & \texttt{godel\_first\_incompleteness} & \texttt{propext, Classical.choice, Quot.sound} \\
G\"odel I (soundness) & \texttt{godel\_first\_incompleteness\_sound} & (none) \\
Truth of $G$ in model & \texttt{godel\_sentence\_true\_in\_sound\_model} & \texttt{propext, Classical.choice, Quot.sound} \\
L\"ob's theorem & \texttt{lob\_theorem} & (none) \\
G\"odel II (HBL D1--D3) & \texttt{godel\_second\_incompleteness} & (none) \\
Q7 exhaustion & \texttt{OrderedSystem.num\_le\_exhaust} & (none) \\
Q8 case-split & \texttt{OrderedSystem.num\_lt\_or\_ge} & (none) \\
Rosser (relative) & \texttt{rosser\_incompleteness\_rel} & \texttt{propext} \\
Rosser (single theory) & \texttt{rosser\_incompleteness} & \texttt{propext} \\
Pairing left inverse & \texttt{unpairNat\_pairNat} & \texttt{propext, Classical.choice, Quot.sound} \\
Decoder left inverse & \texttt{decodeForm\_encodeForm} & \texttt{propext, Classical.choice, Quot.sound} \\
Encoding injectivity & \texttt{encodeForm\_injective} & \texttt{propext, Classical.choice, Quot.sound} \\
Diagonal fn.\ eq. & \texttt{diagFn\_encodeForm} & \texttt{propext, Classical.choice, Quot.sound} \\
Checker correctness & \texttt{synBase\_provable\_iff\_checkBaseProof} & \texttt{propext, Classical.choice, Quot.sound} \\
Tarski (\texttt{SynBase}) & \texttt{synBase\_tarski\_undefinability} & \texttt{propext, Classical.choice, Quot.sound} \\
Tarski in $\mathbb{N}$ & \texttt{std\_tarski\_undefinability} & \texttt{propext, Classical.choice, Quot.sound} \\
Rosser (\texttt{SynBase}) & \texttt{synBase\_undecidable\_via\_rosser} & \texttt{propext, Classical.choice, Quot.sound} \\
True unprov.\ $G$ & \texttt{synBase\_godel\_sentence\_true\_and\_unprovable} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of all 32 declarations in \texttt{TarskiGodel.lean} (namespace \texttt{TarskiGodel}; verbatim transcript in \texttt{anc/verification.log}). Totals: 15 declarations using no axioms, 3 using \texttt{[propext]}, 14 using \texttt{[propext, Classical.choice, Quot.sound]}, and 0 using \texttt{sorryAx} or custom axioms.}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}). No human author is claimed, and this submission is made purely as an open AI-assisted formalization artifact for community review.


\begin{thebibliography}{9}
\bibitem{godel1931}
K.~G\"odel, ``\"Uber formal unentscheidbare S\"atze der Principia Mathematica und verwandter Systeme~I,'' \emph{Monatsh. Math. Phys.}, vol.~38, pp.~173--198, 1931.
\bibitem{tarski1933}
A.~Tarski, ``Poj\c{e}cie prawdy w j\c{e}zykach nauk dedukcyjnych,'' \emph{Trav. Soc. Sci. Lett. Varsovie}, Cl.~III, no.~34, 1933. (German translation: ``Der Wahrheitsbegriff in den formalisierten Sprachen,'' \emph{Studia Philos.}, vol.~1, pp.~261--405, 1935.)
\bibitem{carnap1934}
R.~Carnap, \emph{Logische Syntax der Sprache}, Springer, Vienna, 1934.
\bibitem{rosser1936}
J.~B. Rosser, ``Extensions of some theorems of G\"odel and Church,'' \emph{J. Symbolic Logic}, vol.~1, no.~3, pp.~87--91, 1936.
\bibitem{hilbertbernays1939}
D.~Hilbert and P.~Bernays, \emph{Grundlagen der Mathematik}, vol.~II, Springer, Berlin, 1939.
\bibitem{tmr1953}
A.~Tarski, A.~Mostowski, and R.~M. Robinson, \emph{Undecidable Theories}, North-Holland, Amsterdam, 1953.
\bibitem{lob1955}
M.~H. L\"ob, ``Solution of a problem of Leon Henkin,'' \emph{J. Symbolic Logic}, vol.~20, no.~2, pp.~115--118, 1955.
\bibitem{moura2021}
L.~de Moura and S.~Ullrich, ``The Lean 4 Theorem Prover and Programming Language,'' in \emph{CADE 28}, LNCS 12699, Springer, 2021, pp.~625--635.
\end{thebibliography}
\end{document}